\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[unicode,pdfencoding=auto]{hyperref}

\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,
  pdftitle={Vasconcelos' conjecture on the module of differentials},
  pdfauthor={Chung Pang Mok, Yiqi Xu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbf F}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}
\newcommand{\rr}{\mathfrak r}
\newcommand{\Omg}[1]{\Omega_{#1}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}
\newcommand{\B}{B}
\newcommand{\dif}{\mathrm{d}}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\height}{ht}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\grade}{grade}
\DeclareMathOperator{\Ass}{Ass}

\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\gr}{gr}
\allowdisplaybreaks[1]
\title[Vasconcelos' conjecture on the module of differentials]
{Vasconcelos' conjecture on the module of differentials}

\author{Chung Pang Mok}
\address{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS),
	Shanghai 200433, China}
\email{cpmok@simis.cn}

\author{Yiqi Xu}
\address{Fakult{\"a}t 8 -- Mathematik und Physik,
	Universit{\"a}t Stuttgart,
	Stuttgart, Germany}
\email{xuyiqi1@gmail.com}

\date{November 20, 2026}

\begin{document}
\begin{abstract}
Let $k$ be a field and let $S$ be a local $k$-algebra essentially of finite
type whose module of K\"ahler differentials $\Omg{S/k}$ has finite projective
dimension. A conjecture of Vasconcelos, in the form studied by Herzog and
Briggs, asserts that $S$ is then a complete intersection when
$\operatorname{char}k=0$.
We give a complete proof, in particular one independent of the
Eisenbud--Mazur conjecture, that $S$ is a reduced complete intersection when
$\operatorname{char}k=0$, and, over an arbitrary field, when some minimal prime
of $S$ is a generic point at which $S$ is a field separably generated over
$k$; in the latter case $\pd_S\Omg{S/k}\le1$ and $S$ is essentially smooth at
all of its generic points. In positive characteristic $p$, Vasconcelos'
conjecture for reduced algebras holds for every such algebra exactly when $[k:k^p]\le p$.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:introduction}

Let $k$ be a field and let $S$ be a local ring essentially of finite type
over $k$, that is, a localization of a finitely generated $k$-algebra at a
prime ideal. Vasconcelos conjectured that the projective dimension
$\pd_S\Omg{S/k}$ of the module of K\"ahler differentials can only take the
values $0$, $1$ and $\infty$, for affine algebras over an arbitrary field and
leaving questions of separability aside \cite[\S4, (C2)]{Vas78}. In the form
studied by Herzog \cite[\S1, (C2)]{Her81} and Briggs \cite{Bri22}, for
$\operatorname{char}k=0$, the conjecture asserts that
\begin{equation}
  \text{if $\pd_S\Omg{S/k}<\infty$, then $S$ is a complete intersection.}
  \tag{C2}
\end{equation}
See the introduction of \cite{Bri22} for the history of this conjecture and
of its companion \cite[\S0, (C1)]{Vas78}: for an ideal $I$ of finite
projective dimension in a local ring $R$,
\begin{equation}
  \text{if $\pd_{R/I}(I/I^2)<\infty$, then $I$ is generated by a regular sequence.}
  \tag{C1}
\end{equation}
In characteristic zero, the graded cases of both conjectures were settled by
Avramov and Herzog, (C1) in \cite[Thm.~3]{AH94} and (C2) in
\cite[Thm.~1]{AH94}. Briggs proved (C1) in full \cite[Thm.~A]{Bri22}. For the module
of differentials, Briggs proved the conjecture for algebras without non-trivial
evolutions \cite[Thm.~3.4]{Bri22}, so that in characteristic zero it would
follow from the Eisenbud--Mazur conjecture on evolutions and symbolic squares.
Since the Eisenbud--Mazur conjecture has been shown to fail \cite{MX26}, that
reduction does not prove Herzog's (C2), and a different argument
is needed.

In this paper we prove the conjecture for ordinary K\"ahler differentials in
characteristic zero, and we determine exactly what survives in positive
characteristic.

Throughout, $(R,\n,\kappa)$ denotes a local ring $R$ with maximal
ideal $\n$ and residue field $\kappa$, and $\kappa(\p)$ is the residue field
of a ring at a prime ideal $\p$. For a finite module $M$ over $R$ we write
$\pd_RM$ for its projective dimension, $\mu_R(M)$ for its minimal number of
generators and $\Ass_RM$ for its set of associated primes; $\height I$ is the
height of an ideal $I$, and $\grade I$ is the common length of the maximal
$R$-regular sequences in a proper ideal $I$ \cite[Thm.~16.7]{Mat86}. If $R$ is
Cohen--Macaulay, for instance regular, then
\cite[Thms.~17.3 and~17.4]{Mat86}
\[
  \grade I=\height I\quad\text{and}\quad \depth R_\p=\height\p\quad\text{for every prime ideal }\p .
\] A ring is \emph{non-trivial} if it is not the zero ring. A
\emph{generic point} of a ring is a minimal prime ideal of it.

In positive characteristic $p$ we write $\F_p$ for the prime field and $k^p$ for the
subfield of $p$-th powers of a field $k$.

A local $k$-algebra is
\emph{essentially smooth} if it is a localization of a smooth $k$-algebra,
and a local $k$-algebra
essentially of finite type is called a \emph{complete intersection over $k$}
if it is of the form $R/(g_1,\ldots,g_c)$ with $R$ a localization of a
polynomial ring over $k$ at a prime ideal and $g_1,\ldots,g_c$ an $R$-regular
sequence. Whether a given presentation $S=R/I$ with $R$ regular has $I$
generated by a regular sequence does not depend on the presentation
\cite[Thm.~21.2(ii)]{Mat86}.

\begin{theorem}
\label{thm:A}
Let $k$ be a field of characteristic zero and let $S$ be a non-trivial local
$k$-algebra essentially of finite type. If $\pd_S\Omg{S/k}<\infty$, then
\begin{itemize}
\item $S$ is a reduced complete intersection over $k$, and
\item $\pd_S\Omg{S/k}\le1$.
\end{itemize}
\end{theorem}

Reducedness is a conclusion here, not a hypothesis. In positive
characteristic the conclusion can fail even for domains, and the correct
statement involves the generic points of $S$.

\begin{theorem}
\label{thm:B}
Let $k$ be any field and let $S$ be a non-trivial local $k$-algebra essentially of
finite type with $\pd_S\Omg{S/k}<\infty$. Suppose that for some minimal prime
$\eta$ of $S$ the local ring $S_\eta$ is a field which is separably generated
over $k$. Then
\begin{itemize}
\item $S$ is a reduced complete intersection over $k$,
\item the ring $S_{\eta'}$ is essentially smooth over $k$ for every minimal
  prime $\eta'$ of $S$, and
\item $\pd_S\Omg{S/k}\le1$.
\end{itemize}
\end{theorem}

\begin{corollary}
\label{cor:perfect}
Let $k$ be a perfect field and let $S$ be a non-trivial local $k$-algebra
essentially of finite type with $\pd_S\Omg{S/k}<\infty$. If the local ring
$S_\eta$ is reduced for some minimal prime $\eta$ of $S$, then
\begin{itemize}
\item $S$ is a reduced complete intersection over $k$,
\item the ring $S_{\eta'}$ is essentially smooth over $k$ for every minimal
  prime $\eta'$ of $S$, and
\item $\pd_S\Omg{S/k}\le1$.
\end{itemize}
In particular every reduced such $S$ is a complete intersection over $k$.
\end{corollary}

For reduced algebras the dividing line is the \emph{imperfection degree}
$[k:k^p]$ of the base field $k$.

\begin{theorem}
\label{thm:C}
Let $k$ be a field of positive characteristic $p$. The following are equivalent.
\begin{enumerate}
\item\label{it:C1} $[k:k^p]\le p$.
\item\label{it:C2} Every non-trivial reduced local $k$-algebra $S$ essentially of finite type with
  $\pd_S\Omg{S/k}<\infty$ is a complete intersection over $k$.
\end{enumerate}
\end{theorem}

\subsection*{Outline of the proof}
The proof descends in three steps. Differentials occur only in the first
step.

\medskip\noindent\textbf{Step 1:} \emph{from differentials to a quotient of the conormal module.}
Present $S$ as $R/I$ with $R$ a localization of a polynomial ring in $v$
variables over $k$. The conormal sequence
\[
  I/I^2\xrightarrow{\ \delta\ }S\otimes_R\Omg{R/k}\cong S^v
  \longrightarrow\Omg{S/k}\longrightarrow0
\]
shows that the image $\delta(I/I^2)$ of $\delta$, the module generated by the rows of the
Jacobian matrix, is a quotient of $I/I^2$ with $\pd_S\delta(I/I^2)<\infty$ exactly when
$\pd_S\Omg{S/k}<\infty$. At a generic point of $S$ whose local ring is a
separably generated field, the Jacobian criterion says that $\delta(I/I^2)$ has rank at
least $\height I$; hence $\delta(I/I^2)$ needs at least $\height I$ generators. The conjecture is thereby
reduced to a statement in which differentials do not appear: a quotient of
$I/I^2$ of finite projective dimension cannot have more than $\height I$
generators, and if it has that many, then $I$ is generated by a regular
sequence.

To state it, let $(R,\n,\kappa)$ be a local ring, $I\subsetneq R$ an ideal and
$S=R/I$. Let
\[
  \sigma\colon I/I^2\longrightarrow N
\]
be an $S$-linear map into a finitely generated $S$-module, and for $g\in I$
write $[g]$ for the image of $\sigma(\bar g)$ in $N/\n N$, where $\bar g$ is
the class of $g$ in $I/I^2$. The statement does not require $R$ to be regular:
it holds whenever $S$ has finite projective dimension over $R$, with the grade
of $I$ in place of its height.

\begin{theorem}
\label{thm:quotient}
Let $(R,\n,\kappa)$ be a Noetherian local ring and $I\subsetneq R$ an ideal
such that $S=R/I$ has finite projective dimension over $R$. Let
$\sigma\colon I/I^2\twoheadrightarrow N$ be a
surjective $S$-linear map onto a finitely generated $S$-module with
$\pd_SN<\infty$.
\begin{enumerate}
\item\label{it:q1} $\mu_S(N)\le\grade I$.
\item\label{it:q2} If $\mu_S(N)\ge\grade I$, then equality holds and $I$ is generated by
  an $R$-regular sequence whose images form a basis of $N/\n N$.
\item\label{it:q3} If $\mu_S(N)=\grade I-1$ and $\depth R_\p=\grade I$ for
  every associated prime $\p$ of the $R$-module
  $S$, then $I$ is generated by an $R$-regular
  sequence.
\end{enumerate}
\end{theorem}

If $R$ is regular, then $\pd_RS<\infty$ by Serre's theorem
\cite[\href{https://stacks.math.columbia.edu/tag/00O7}{Tag~00O7}]{stacks-project},
$\grade I=\height_RI$ and $\depth R_\p=\height_R\p$; in parts~\ref{it:q2}
and~\ref{it:q3} the ring $S$ is then a complete intersection.
Step~1 applies the theorem in this case to the image $N=\delta(I/I^2)$, with $\sigma$ induced by $\delta$.
For $N=I/I^2$ and $\sigma$ the identity one has
\[
  \mu_S(N)=\mu_R(I)\ge\height_RI\ge\grade I,
\]
so part~\ref{it:q2} recovers the theorem of Briggs
\cite[Thm.~A]{Bri22}, that is, (C1): if $\pd_RS<\infty$ and $\pd_S(I/I^2)<\infty$, then $I$ is generated by a
regular sequence. For regular $R$ and a free module $N$ of rank $\height_RI$, part~\ref{it:q2} is the
classical criterion of Vasconcelos on free conormal summands
\cite[\S2, Prop.]{Vas68}. The Jacobian image is a priori neither free nor all
of $I/I^2$, and this is why the general statement is needed.

Granting Theorem~\ref{thm:quotient}, part~\ref{it:q2} shows that $S$ is a complete
intersection in the situation of Theorem~\ref{thm:B}. Only afterwards do we
obtain injectivity of the conormal map, the bound $\pd_S\Omg{S/k}\le1$, and
reducedness together with smoothness at the generic points, all from one
computation at the associated primes of $S$. There the module of
differentials, having finite projective dimension over a ring of depth zero,
is free of the same rank as at the given generic point. Hence the Jacobian
matrix of the regular generators of $I$ has an invertible maximal minor, $S$
is smooth over $k$ there, and a regular local ring of depth zero is a field.
In characteristic zero the hypothesis on the generic point holds
automatically: the module of differentials is free at every generic point,
and in characteristic zero this already makes the local ring regular. Thus
Theorem~\ref{thm:A} is a corollary of Theorem~\ref{thm:B}. Over an imperfect field with $[k:k^p]\le p$ the rank of
$N$ at a generic point may drop by one, and part~\ref{it:q3} takes over. Over every
field with $[k:k^p]>p$ a one-dimensional local domain with free differentials
which is not a complete intersection is obtained from the monomial curve
$(t^3,t^4,t^5)$ by a purely inseparable change of coordinates
(Proposition~\ref{prop:domain}).

\medskip\noindent\textbf{Step 2:} \emph{from a quotient of the conormal module to a change of rings.} To prove
Theorem~\ref{thm:quotient} one chooses an $R$-regular sequence
$g_1,\ldots,g_\ell$ in $I$ such that $[g_1],\ldots,[g_\ell]$ are linearly
independent and which cannot be prolonged by an element of $I$ with these
two properties, and passes to
\[
  Q=R/(g_1,\ldots,g_\ell),\qquad J=I/(g_1,\ldots,g_\ell),\qquad Q/J=S .
\]
The \emph{residual ideal} $J$ has grade
\[
  \grade J=\grade I-\ell .
\] If $S$ has finite projective
dimension over $Q$, two elementary facts finish the proof. First, an ideal of
grade zero with a cyclic quotient of finite projective dimension is zero; so
$J$ contains a nonzerodivisor unless $J=0$, and prime avoidance shows that
$[g_1],\ldots,[g_\ell]$ span $N/\n N$, for otherwise the sequence could be
prolonged. Second, an ideal of grade one with such a quotient is principal if
$Q$ has depth one at every associated prime of the quotient. The second fact
rests on the
factorization of ideals with finite free resolutions due to Buchsbaum and
Eisenbud \cite[Cor.~5.2]{BE74}; this is the only result beyond the textbooks
which is quoted in this paper, and it is needed only for part~\ref{it:q3}, that is,
only for Theorem~\ref{thm:C}. Everything therefore depends on transferring
finite projective dimension from $R$ to $Q$.

\begin{theorem}[change of rings along a regular sequence]
\label{thm:prescribed}
Let $(R,\n,\kappa)$ be a Noetherian local ring and $I\subsetneq R$ an ideal
such that $S=R/I$ has finite projective dimension over $R$; this holds for
every $I$ when $R$ is regular. Let $\sigma\colon I/I^2\to N$ be an $S$-linear
map into a finitely generated $S$-module with $\pd_SN<\infty$. If
$g_1,\ldots,g_t\in I$ is an $R$-regular sequence such that
$[g_1],\ldots,[g_t]$ are linearly independent over $\kappa$, where $[g]$
denotes the image of $\sigma(\bar g)$ in $N/\n N$, then
\[
  \pd_{R/(g_1,\ldots,g_t)}S\ \le\ \pd_RS-t\ <\ \infty .
\]
\end{theorem}

The regular sequence in this theorem is chosen in advance and is not
extracted from homological data, and neither freeness of $N$ nor injectivity
of $\sigma$ is assumed. This is the main technical result of the paper.

\medskip\noindent\textbf{Step 3:} \emph{the change of rings.}
Theorem~\ref{thm:prescribed} is proved by removing one regular element at a
time, in the residue algebra $\B=\kappa\otimes_R\cR$ of a free DG algebra
resolution $\cR$ of $S$ over $R$ which has a variable $e_j$ of degree one for
each generator $g_j$ of $I$. A finite free resolution of $N$, of length $r$,
yields for every $S$-linear functional $\lambda\colon N\to\kappa$ a
derivation $D_\lambda$ of $\B$ of degree $-1$ with
$D_\lambda(e_j)=\lambda\sigma(\bar g_j)$ whose commutator with the
differential takes values in the ideal generated by the variables of degree
less than $r$. This alone makes the commutator nilpotent in each degree,
within a range depending only on $r$ (Proposition~\ref{prop:F}); the construction originates in the proofs of
\cite[Lem.~2.6 and Thm.~2.7]{Bri22}. A derivation $D$ of this kind with
$D(e_1)=1$ forces the top group $\Tor^{R/(g_1)}_{\pd_RS}(S,\kappa)$ to
vanish, so the projective dimension drops by one
(Lemma~\ref{lem:onestep}). The derivations dual to the selected elements
descend to the successive quotients, and the step can be repeated $t$ times
without changing $N$. The argument is self-contained; in particular, the
Eisenbud--Mazur conjecture is not used.

\subsection*{Organization}
The sections follow the three steps in reverse order, so that every result
is proved before it is used.

Section~\ref{sec:prelim} prepares Step~3. It fixes the DG algebra resolution
$\cR$ of $S$ and its residue algebra $\B$, and shows that a free DG module
with triangular differential over $\cR$ resolves its reduction
(Lemma~\ref{lem:basis}).

Section~\ref{sec:contractions} carries out the first half of Step~3. It
constructs the derivation $D_\lambda$ of $\B$ from a finite free resolution
of $N$ and proves that its commutator with the differential is nilpotent
within a range depending only on $r$ (Proposition~\ref{prop:F}).

Section~\ref{sec:change} completes Step~3. One regular element is removed in
Lemma~\ref{lem:onestep}, and repeating this along the prescribed sequence
proves Theorem~\ref{thm:prescribed}.

Section~\ref{sec:quotients} carries out Step~2. It treats the residual
ideal in grades zero and one (Lemmas~\ref{lem:fullrank}
and~\ref{lem:heightone}) and proves Theorem~\ref{thm:quotient} with a
maximal regular sequence whose images in $N/\n N$ are linearly independent.

Section~\ref{sec:differentials} carries out Step~1. It computes the rank of
the Jacobian image at a generic point (Lemma~\ref{lem:rank}) and proves
Theorem~\ref{thm:B}, Theorem~\ref{thm:A} and Corollary~\ref{cor:perfect}.

Section~\ref{sec:threshold} carries out Step~1 in positive characteristic.
Theorem~\ref{thm:quotient}\ref{it:q3} gives Corollary~\ref{cor:defect} and
the implication \ref{it:C1}$\Rightarrow$\ref{it:C2} of Theorem~\ref{thm:C};
Proposition~\ref{prop:domain} gives the converse.

\bigskip

\noindent {\bf Declaration of generative AI:} As the outcome of about three
weeks of intensive discussion between the second author and a ChatGPT model,
a proof was proposed which rests on two deep results, Briggs' theorem on radical elements of
the homotopy Lie algebra \cite[Thm.~2.7]{Bri22} and a theorem of Briggs,
Grifo and Pollitz on cohomological support varieties \cite{BGP24}. A careful
study of their proofs showed which parts of them the argument actually needs,
and this led to the comparatively elementary proof given here, which uses
neither result. The authors reviewed and edited the content as needed and
take full responsibility for the content of the article.

\section{Conventions and resolutions}
\label{sec:prelim}

This section fixes conventions and constructs the resolution of $S$ in which
the computations of Sections~\ref{sec:contractions} and~\ref{sec:change} take
place. All rings are commutative and Noetherian. In a minimal free resolution
of a finite module $M$ over a local ring $(T,\m,\kappa)$ all differentials
vanish after tensoring with $\kappa$; therefore, if $\Tor^T_q(M,\kappa)=0$
for some $q\ge1$, then $\pd_TM\le q-1$.

\subsection{DG algebras and modules}
\label{subsec:dg}
Let $S=R/I$ be a quotient of a local ring $(R,\n,\kappa)$ and let $g\in I$.
Finite projective dimension of $S$ over the quotient $R/(g)$ will be detected
on $\Tor^{R/(g)}(S,\kappa)$. To compare it with $\Tor^R(S,\kappa)$ we resolve
$S$ over $R$ by an algebra in which $g$ is the differential of a variable
$e$; dividing out $g$ and $e$ then yields a resolution over $R/(g)$.
Resolutions of this kind were introduced by Tate \cite[\S2]{Tat57}. The
multiplication is what makes derivations available, and a derivation of a
free algebra is determined by its values on the variables.

We use homological grading, with differentials of degree $-1$. Every
differential is denoted by $\partial$, the degree of a homogeneous element
$a$ by $|a|$, and the component of degree $k$ of a graded object $M$ by $M_k$;
$H(M)$ is the homology of $M$ in all degrees together. A DG algebra
is strictly graded-commutative and concentrated in nonnegative degrees. A DG
module $P$ over a DG algebra $\cT$ satisfies
\[
  \partial(ap)=\partial(a)p+(-1)^{|a|}a\,\partial(p),
\]
and we put
\[
  pa=(-1)^{|a||p|}ap .
\] A \emph{derivation of degree $-1$} from $\cT$ to $P$ is
a map $\beta$, linear over the ring $\cT_0$, which lowers degrees by one and
satisfies
\[
  \beta(ab)=\beta(a)b+(-1)^{|a|}a\,\beta(b).
\]
For a ring $T$ and a set $Y$ of variables of positive degrees, $T[Y]$ denotes
the free strictly graded-commutative $T$-algebra on $Y$: polynomial in the
variables of even degree and exterior in those of odd degree. A
\emph{monomial} is a product of variables; the monomials form a $T$-basis of
$T[Y]$. A derivation of degree $-1$ from $T[Y]$ to a graded module is
determined by its values on $Y$, and these may be prescribed arbitrarily in
the right degrees.

\subsection{A free resolution by a DG algebra}
\label{subsec:model}
Let $(R,\n,\kappa)$ be a local ring, $I\subsetneq R$ an ideal with generators
$g_1,\ldots,g_n$, not necessarily minimal, and $S=R/I$. Let $\cR=R[X]$ be a
free DG $R$-algebra on variables $X=X_1\sqcup X_2\sqcup\cdots$, with $X_k$ in
degree $k$, such that
\begin{equation}
  \begin{aligned}
    X_1&=\{e_1,\ldots,e_n\}, &\qquad \partial e_j&=g_j\quad(1\le j\le n),\\
    H_0(\cR)&=S, & H_k(\cR)&=0\quad(k\ge1).
  \end{aligned}
  \label{eq:model}
\end{equation}
Such an algebra exists \cite[Thm.~1]{Tat57}: start from the Koszul complex $R[X_1]$ and, for
$k=1,2,\ldots$ in turn, adjoin variables of degree $k+1$ whose differentials
are cycles representing generators of the $R$-module $H_k$ of the algebra
built so far. The elements of degree at most $k$ are unchanged by this step,
so the homology in degrees below $k$ is unchanged and $H_k$ becomes zero. Each
$\cR_k$ is a free $R$-module and $\cR_0=R$, so $\cR$ is a free resolution of
$S$ over $R$. We put
\[
  \B=\kappa\otimes_R\cR=\kappa[X],\qquad H_j(\B)=\Tor^R_j(S,\kappa).
\]
Then $\B_0=\kappa$, and every $e_j$ is a cycle of $\B$ because $g_j\in\n$.
For $g\in I$ we write $\bar g$ for its class in $I/I^2$. When an $S$-linear
map $\sigma\colon I/I^2\to N$ into a finitely generated $S$-module is given,
$[g]$ denotes the image of $\sigma(\bar g)$ in $N/\n N$, as in the
Introduction.

A DG module as in the next lemma is built by adjoining free generators one
degree at a time, and such a module cannot distinguish quasi-isomorphic
algebras: this is the DG form of the fact that tensoring with a bounded below
complex of free modules preserves quasi-isomorphisms. We use the lemma twice:
to lift a finite resolution over $S$ to a DG module over $\cR$, and to compute
$\Tor$ over a quotient of $R$ by a regular element.

\begin{lemma}
\label{lem:basis}
Let $\cT\to U$ be a surjective quasi-isomorphism of DG algebras. Let $M$ be a
DG $\cT$-module which is graded free on homogeneous basis elements of
nonnegative degrees, such that the differential of every basis element is a
$\cT$-linear combination of basis elements of smaller degree. Then
$M\to U\otimes_\cT M$ is a surjective quasi-isomorphism.
\end{lemma}

\begin{proof}
Let $\mathfrak k=\ker(\cT\to U)$, an acyclic DG ideal. The kernel of
$M\to U\otimes_\cT M$ is the direct sum of the $\mathfrak kv$ over the basis
elements $v$, and it suffices to show that it is acyclic. Let $z$ be a
homogeneous cycle in it, let $q$ be the largest degree of a basis element
occurring in $z$, and write the corresponding part of $z$ as
$\sum_{|v|=q}a_vv$ with $a_v\in\mathfrak k$. Since $\partial v$ involves only
basis elements of degree less than $q$, the coefficient of $v$ in
$\partial z=0$ is $\partial a_v$; hence $\partial a_v=0$. Choose
$b_v\in\mathfrak k$ with $\partial b_v=a_v$. Then
$z-\partial\bigl(\sum_{|v|=q}b_vv\bigr)$ is a cycle in the kernel which
involves only basis elements of degree less than $q$. As $z$ involves
finitely many basis elements, of nonnegative degrees, repeating this step
exhibits $z$ as a boundary.
\end{proof}

\section{Derivations from a finite free resolution}
\label{sec:contractions}

This section constructs, from a finite free resolution of $N$, the
derivations with which a regular element will be divided out in
Section~\ref{sec:change}.

\subsection{Motivation}
\label{subsec:motivation}
Keep the notation of \S\ref{subsec:model}, let $\sigma\colon I/I^2\to N$ be
an $S$-linear map into a finitely generated $S$-module with $\pd_SN<\infty$,
and suppose that $g=g_1$ is a nonzerodivisor of $R$ with $[g]\ne0$. Put $Q=R/(g)$. We want to show that
$\pd_QS<\infty$.

The prototype is the argument of Vasconcelos for a free module $N$
\cite[\S2, Prop.]{Vas68}. The homomorphism $S\to I/gI$, $1\mapsto g$, is well
defined. Since $g$ is a nonzerodivisor on $R$ and on $I$, a finite free
resolution of $I$ over $R$ reduces modulo $g$ to a free resolution of $I/gI$
over $Q$, so
\[
  \pd_Q(I/gI)\le\pd_RI=\pd_RS-1 .
\]
If $N$ is free, there is an
$S$-linear map $N\to S$ taking $\sigma(\bar g)$ to $1$, and composing it with
$I/gI\to I/I^2\xrightarrow{\sigma}N$ splits the map $S\to I/gI$. Thus $S$ is
a direct summand of $I/gI$ over $Q$, and $\pd_QS\le\pd_RS-1$. When $N$ is not
free there is no such splitting: the only functionals at our disposal are the
maps $\lambda\colon N\to\kappa$ with $\lambda\sigma(\bar g)=1$. The
construction of this section is what remains of the splitting over the
residue field.

In terms of resolutions, we want to compare the homology of $\B$, which is
$\Tor^R(S,\kappa)$ and is bounded when $\pd_RS<\infty$, with the homology of
$C=\B/(e_1)$, which will turn out to be $\Tor^{Q}(S,\kappa)$
(Lemma~\ref{lem:onestep}). As a graded algebra $\B$ is the tensor product
over $\kappa$ of $C$ and the exterior algebra on $e_1$, and the simplest way to pass from $\B$ to $C$ is to contract
against $e_1$: one looks for a derivation $D$ of $\B$ of degree $-1$ with
$D(e_1)=1$. If $D$ commuted with the differential in the graded sense, that
is, if
\[
  \theta=\partial D+D\partial
\]
vanished, then $\B$ would split as a
complex into $C$ and a shifted copy of $C$, and boundedness would pass from
$H(\B)$ to $H(C)$ at once. This is the chain-level form of the splitting
above, and it is what happens when $N$ is free. In general $\theta\ne0$. The map
which $\theta$ induces on $H(C)$ lowers degrees by two; it plays the role, on
$\Tor$, of the operators of degree two attached to the hypersurface $R/(g)$
by Gulliksen \cite[Thm.~3.1]{Gul74} and Eisenbud \cite[\S1]{Eis80}, for which finite
projective dimension over $R/(g)$ is a nilpotence property. We use this
comparison only as a guide and do not need to make it precise. The task is to
choose $D$ in such a way that $\theta$ is visibly nilpotent in each degree.

The values $D(e_j)$ are forced on us only through a functional on the
conormal module. Indeed, a variable $x$ of degree two has
$\partial x=\sum_{j=1}^na_je_j$ with $\sum_{j=1}^na_jg_j=0$, and for $\theta(x)$ to have
no component in degree zero one needs
\[
  \sum_{j=1}^n\bar a_jD(e_j)=0,
\]
where $\bar a_j$ is the image of $a_j$ in $\kappa$; so
$g_j\mapsto D(e_j)\in\kappa$ should come from an $S$-linear map
$I/I^2\to\kappa$. Extending $D$ to the higher variables of $\cR$ means
solving one equation per variable, and over $\kappa$ these equations have no
reason to be solvable. The idea, which goes back to the proofs of
\cite[Lem.~2.6 and Thm.~2.7]{Bri22}, is to solve them one level higher.
If the functional factors as $\lambda\sigma$ through the module $N$, with a
finite free resolution $G$ of length $r$, one first lifts $\sigma$ to a derivation $\beta$
from $\cR$ into a DG module $P$ lifting $G$; there the equations are solvable
because $P$ is a resolution of $N$. One then composes with the projection of
$P$ onto $\kappa$ given by $\lambda$. The only step which does not commute
with differentials is this last projection, and it fails to commute only
through basis elements of $G$ of degree at least two, with defects of
positive degree at most $r-1$. Thus $\theta$ takes values in the ideal
generated by the variables of degree less than $r$, and on each of these
variables a bounded number of applications of $\theta$ reaches degree zero.
This is all that is needed for nilpotence.

\subsection{The construction}

\begin{proposition}
\label{prop:F}
Let $(R,\n,\kappa)$, $I=(g_1,\ldots,g_n)$, $S=R/I$, $\cR$ and $\B$ be as in
\S\ref{subsec:model}. Let $\sigma\colon I/I^2\to N$ be an $S$-linear map into
an $S$-module $N$ which has a resolution $G\to N$ by finitely generated free
$S$-modules $G_0,\ldots,G_r$. For every $S$-linear map
$\lambda\colon N\to\kappa$ there is a derivation
$D_\lambda\colon\B\to\B$ of degree $-1$ such that
\begin{equation}
  D_\lambda(e_j)=\lambda\sigma(\bar g_j)\qquad(1\le j\le n)
  \label{eq:coordinates}
\end{equation}
and such that the commutator
\[
  \theta_\lambda=[\partial,D_\lambda]=\partial D_\lambda+D_\lambda\partial
\]
satisfies
\begin{equation}
  \theta_\lambda^u(\B_{k+2u})=0
  \label{eq:vanishing}
\end{equation}
\noindent for all integers $k\ge0$ and $u\ge1$ with
\[
  u>k\lfloor r/2\rfloor .
\]
Moreover $\theta_\lambda$ is a chain map and a derivation of $\B$ of degree
$-2$, its image is contained in the ideal of $\B$ generated by the variables
of degrees $1,\ldots,r-1$, and $\theta_\lambda=0$ if $r\le1$.
\end{proposition}

\begin{proof}
Write $\rho\colon G_0\to N$ for the augmentation and choose bases of the
$G_k$.

\medskip
\emph{Step 1: lifting the resolution.} We construct a DG $\cR$-module $P$,
graded free on a finite basis $\Pi=\Pi_0\sqcup\cdots\sqcup\Pi_r$ with $\Pi_k$
in degree $k$ and in bijection with the chosen basis of $G_k$, such that the
differential of each element of $\Pi_k$ involves only $\Pi_0,\ldots,\Pi_{k-1}$
and such that $S\otimes_\cR P=G$. Put $\partial p=0$ for $p\in\Pi_0$. Suppose
that the differential has been defined on $\Pi_0,\ldots,\Pi_{k-1}$, so that
the free module $P^{<k}$ on these elements is a DG module with
$S\otimes_\cR P^{<k}=G_{<k}$, the part of $G$ in degrees less than $k$. By Lemma~\ref{lem:basis}, applied to the
augmentation $\cR\to S$, the projection $P^{<k}\to G_{<k}$ is a surjective
quasi-isomorphism. For $p\in\Pi_k$ with image $\bar p\in G_k$, the element
$\partial\bar p\in G_{k-1}$ is a cycle. Lift it to an element of $P^{<k}$ of
degree $k-1$; the differential of this lift lies in the acyclic kernel of the
projection and is a cycle there, so after subtracting a primitive in the
kernel we obtain a cycle $z_p\in P^{<k}$ lifting $\partial\bar p$. Put
$\partial p=z_p$. This defines $P$. By Lemma~\ref{lem:basis} again,
$\varphi\colon P\to G$ is a surjective quasi-isomorphism, hence so is
\[
  \varepsilon=\rho\varphi\colon P\longrightarrow N .
\]
Only the basis of $P$ is finite; $P$ itself is not bounded.

\medskip
\emph{Step 2: lifting the conormal map.} We construct a derivation
$\beta\colon\cR\to P$ of degree $-1$ with
\begin{equation}
  \partial\beta=-\beta\partial,\qquad
  \varepsilon\beta(e_j)=\sigma(\bar g_j)\quad(1\le j\le n).
  \label{eq:beta}
\end{equation}
Choose $\beta(e_j)\in P_0$ with $\varepsilon\beta(e_j)=\sigma(\bar g_j)$. The
first identity holds on $e_j$ because $\partial P_0=0$ and $\beta$ vanishes on
$\cR_0=R$. Let $x\in X_k$ with $k\ge2$, and suppose that $\beta$ has been
defined on the variables of degree less than $k$ and satisfies
$\partial\beta=-\beta\partial$ on the subalgebra they generate, which contains
$\partial x$. Then $\partial\beta(\partial x)=-\beta(\partial^2x)=0$, so
$\beta(\partial x)$ is a cycle of $P$ of degree $k-2$. If $k\ge3$ it is a
boundary because $H_{k-2}(P)=0$. If $k=2$, write
$\partial x=\sum_{j=1}^na_je_j$ with $a_j\in R$; then $\sum_{j=1}^na_jg_j=0$ and
\[
  \varepsilon\beta(\partial x)=\sum_{j=1}^na_j\sigma(\bar g_j)
  =\sigma\Bigl(\overline{\textstyle\sum_{j=1}^na_jg_j}\Bigr)=0,
\]
so $\beta(\partial x)$ is again a boundary, since $\varepsilon$ induces
$H_0(P)\cong N$. Choose $\beta(x)$ with
$\partial\beta(x)=-\beta(\partial x)$. Since $\partial\beta+\beta\partial$
is additive, $R$-linear and satisfies the product rule
$ab\mapsto(\partial\beta+\beta\partial)(a)\,b+a\,(\partial\beta+\beta\partial)(b)$,
it vanishes on $\cR$ once it vanishes on the variables. The map $\beta$ does not depend on $\lambda$.

\medskip
\emph{Step 3: projecting to $\kappa$.} Put $\bar P=\kappa\otimes_RP$, a
graded free $\B$-module on $\Pi$, and $\bar\beta=\kappa\otimes_R\beta$. Let
$\gamma_\lambda\colon\bar P\to\B$ be the $\B$-linear map of degree zero with
\[
  \gamma_\lambda(p)=
  \begin{cases}
    \lambda\rho(\bar p)&\text{if }p\in\Pi_0,\\
    0&\text{if }p\in\Pi_k,\ k\ge1,
  \end{cases}
  \qquad\text{and put}\qquad D_\lambda=\gamma_\lambda\bar\beta .
\]
Then $D_\lambda$ is a derivation of degree $-1$, and
\eqref{eq:coordinates} follows from \eqref{eq:beta}. By \eqref{eq:beta},
\begin{equation}
  \theta_\lambda=\partial\gamma_\lambda\bar\beta+\gamma_\lambda\bar\beta\partial
  =\alpha_\lambda\bar\beta,\qquad
  \alpha_\lambda=\partial\gamma_\lambda-\gamma_\lambda\partial .
  \label{eq:defect}
\end{equation}
The \emph{defect} $\alpha_\lambda$ satisfies
$\alpha_\lambda(ap)=(-1)^{|a|}a\,\alpha_\lambda(p)$ for $a\in\B$. It vanishes
on $\Pi_0$. On $p\in\Pi_1$ its value is
\[
  \alpha_\lambda(p)=-\gamma_\lambda(\partial p)=-\lambda\rho(\partial\bar p)=0,
\]
because $\rho\partial=0$ on $G_1$. On $p\in\Pi_j$ with $j\ge2$ its value is an
element $\alpha_\lambda(p)\in\B_{j-1}$, of positive degree at most $r-1$.
Let $\mathfrak J\subseteq\B$ be the ideal generated by the variables of
degrees $1,\ldots,r-1$. A monomial of positive degree $j$ contains a variable
of degree at most $j$, so every homogeneous element of $\B$ of positive degree
at most $r-1$ lies in $\mathfrak J$. Hence
\begin{equation}
  \theta_\lambda(\B)\subseteq\mathfrak J,
  \label{eq:image}
\end{equation}
and $\theta_\lambda=0$ if $r\le1$, in which case $\mathfrak J=0$. As the
commutator of two derivations of odd degree, $\theta_\lambda$ is a derivation
of degree $-2$, and
\[
  \partial\theta_\lambda=\partial D_\lambda\partial=\theta_\lambda\partial .
\]

\medskip
\emph{Step 4: powers of $\theta_\lambda$.} If
$r\le1$, then $\theta_\lambda=0$ and \eqref{eq:vanishing} holds. Let $r\ge2$ and put
$h=\lfloor r/2\rfloor\ge1$. For a variable $y$ of degree at most $r-1$, the
element $\theta_\lambda^h(y)$ lies in $\mathfrak J$ by \eqref{eq:image} and has degree
\[
  |y|-2h\le r-1-2h\le0 .
\]
As $\mathfrak J$ has no nonzero elements of degree zero, $\theta_\lambda^h(y)=0$. We
claim that
\begin{equation}
  \theta_\lambda^{hn+1}(\B)\subseteq\mathfrak J^{\,n+1}\qquad(n\ge0).
  \label{eq:powers}
\end{equation}
For $n=0$ this is \eqref{eq:image}. Let $n\ge1$ and $b\in\B$, and write
$\theta_\lambda(b)=\sum_ya_yy$, a finite sum over variables $y$ of degrees
$1,\ldots,r-1$ with $a_y\in\B$. Since $\theta_\lambda$ is a derivation of even
degree,
\[
  \theta_\lambda^{hn}(a_yy)=\sum_{i=0}^{hn}\binom{hn}{i}\,\theta_\lambda^{hn-i}(a_y)\,\theta_\lambda^i(y).
\]
The terms with $i\ge h$ vanish. For $i<h$ the factor $\theta_\lambda^i(y)$ lies in
$\mathfrak J$, by \eqref{eq:image} if $i\ge1$, and
\[
  \theta_\lambda^{hn-i}(a_y)=\theta_\lambda^{h(n-1)+1}\bigl(\theta_\lambda^{h-1-i}(a_y)\bigr)\in\mathfrak J^{\,n}
\]
by induction. Hence $\theta_\lambda^{hn+1}(b)\in\mathfrak J^{\,n+1}$, which proves
\eqref{eq:powers}. Finally, $\mathfrak J$ is generated in positive degrees, so
$\mathfrak J^{\,k+1}$ has no nonzero elements of degree $k$. If $u>hk$, then
$u\ge hk+1$, and \eqref{eq:powers} gives
\[
  \theta_\lambda^u(\B_{k+2u})\subseteq\bigl(\mathfrak J^{\,k+1}\bigr)_k=0,
\]
which proves \eqref{eq:vanishing}.
\end{proof}

\section{Change of rings}
\label{sec:change}

\subsection{One regular element}
The next lemma isolates what a derivation of degree $-1$ with nilpotent commutator gives.
Its proof is the chain-level form of the argument by the change-of-rings
exact sequence below. Let $S$ be a
quotient of a local ring $(T,\m,\kappa)$ with $\pd_TS<\infty$, and let $f$
be a nonzerodivisor of $T$ which maps to zero in $S$. For $U=T/(f)$ there
is an exact sequence
\[
  \cdots\to\Tor^T_k(S,\kappa)\to\Tor^U_k(S,\kappa)\xrightarrow{\ \chi\ }
  \Tor^U_{k-2}(S,\kappa)\to\Tor^T_{k-1}(S,\kappa)\to\cdots,
\]
so $\chi$ is surjective onto $\Tor^U_k(S,\kappa)$ for $k\ge\pd_TS$, and
the group $\Tor^U_{\pd_TS}(S,\kappa)$ vanishes as soon as some power of $\chi$ kills
$\Tor^U_{\pd_TS+2u}(S,\kappa)$. This general sequence is not used below. In
the proof its role is played by the short exact sequence of complexes given
by multiplication by $e$, and the connecting map of that sequence is the map
induced by $[\partial,D]$ for any derivation $D$ with $D(e)=1$.

\begin{lemma}
\label{lem:onestep}
Let $(T,\m,\kappa)$ be a local ring, let $S$ be a non-trivial quotient of $T$ with
$\pd_TS<\infty$, and let $f\in\ker(T\to S)$ be a nonzerodivisor of $T$.
Let $\cT=T[Y]$ be a free DG $T$-algebra with $H_0(\cT)=S$ and $H_k(\cT)=0$ for
$k\ge1$, having a variable $e$ of degree one with $\partial e=f$, and put
$\B=\kappa\otimes_T\cT$.
\begin{enumerate}
\item\label{it:os1} The DG algebra $\cT/(f,e)$ is a free DG algebra over $U=T/(f)$ on the
  variables $Y\setminus\{e\}$, and it is a free resolution of $S$ over $U$.
  In particular $H(\B/(e))=\Tor^U(S,\kappa)$.
\item\label{it:os2} Suppose that $D$ is a derivation of $\B$ of degree $-1$ with $D(e)=1$
  and that $\theta=[\partial,D]$ satisfies $\theta^u(\B_{\pd_TS+2u})=0$ for some
  integer $u\ge1$. Then
  \[
    \pd_{T/(f)}S\ \le\ \pd_TS-1 .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal K=T[e]\subseteq\cT$, the Koszul complex on $f$. Since $f$ is a
nonzerodivisor, $\mathcal K\to U$ is a surjective quasi-isomorphism. As a graded
$\mathcal K$-module, $\cT$ is free on the monomials in the variables other than $e$,
and the differential of such a monomial of degree $q$ is a $\mathcal K$-linear
combination of monomials of degree less than $q$. By Lemma~\ref{lem:basis},
\[
  \cT\longrightarrow U\otimes_{\mathcal K}\cT=\cT/(f,e)
\]
is a quasi-isomorphism. The target is $U[Y\setminus\{e\}]$ as a graded
algebra, so it is a complex of free $U$-modules resolving $S$, and tensoring
it with $\kappa$ gives $C:=\B/(e)$.

(2) We have $\pd_TS\ge1$: the nonzerodivisor $f$ annihilates the non-trivial ring $S$, so $S$ is
not free over $T$. By~\ref{it:os1} and the remark at the
beginning of Section~\ref{sec:prelim} it suffices to prove $H_{\pd_TS}(C)=0$. Recall
that $H_k(\B)=\Tor^T_k(S,\kappa)=0$ for $k>\pd_TS$.

As a graded algebra $\B$ is free over the exterior algebra on the cycle $e$,
the projection $\B\to C$ has kernel $e\B$, and $\partial(eb)=-e\,\partial b$.
Hence left multiplication by $e$ gives a short exact sequence of complexes
\[
  0\longrightarrow C[1]\xrightarrow{\ e\ }\B\longrightarrow C\longrightarrow0,
\]
where $C[1]_k=C_{k-1}$ with differential $-\partial$. Its long exact homology
sequence
\cite[\href{https://stacks.math.columbia.edu/tag/0111}{Tag~0111}]{stacks-project}
contains the exact sequences
\[
  H_{k+2}(C)\xrightarrow{\ \tau\ }H_k(C)\longrightarrow H_{k+1}(\B),
\]
so $\tau$ is surjective for $k\ge\pd_TS$. Now
\[
  \theta(e)=\partial(1)+D(\partial e)=0,
\]
so the derivation $\theta$ preserves the ideal $e\B$ and induces a chain map
$\bar\theta$ on $C$. To compute $\tau$, let $\bar c\in C_{k+2}$ be a cycle,
lift it to $c\in\B_{k+2}$ and write $\partial c=eb$. Then $\tau[\bar c]=[\bar b]$,
while $D(e)=1$ gives
\[
  \theta c=\partial(Dc)+D(eb)=\partial(Dc)+b-eD(b),
\]
that is,
\[
  \bar b=\bar\theta\,\bar c-\partial\,\overline{Dc}\qquad\text{in }C .
\]
Thus $\tau$ is the map $H(\bar\theta)$ induced by $\bar\theta$. Consequently
\[
  \tau^u=H(\bar\theta^{\,u})\colon H_{\pd_TS+2u}(C)\longrightarrow H_{\pd_TS}(C)
\]
is surjective, as a composite of surjections. It is also zero, because
$\bar\theta^{\,u}(C_{\pd_TS+2u})$ is the image of $\theta^u(\B_{\pd_TS+2u})=0$. Hence
$H_{\pd_TS}(C)=0$.
\end{proof}

Note that $D$ is applied only to elements of $\B$; it need not induce a map
on $C=\B/(e)$. The lemma holds in every characteristic and involves no completeness
hypothesis.

\subsection{Proof of Theorem~\ref{thm:prescribed}}
If $t=0$ there is nothing to prove. Let $t\ge1$ and extend
the given sequence to a finite generating list $g_1,\ldots,g_n$ of $I$. Form
$\cR$ and $\B$ as in \S\ref{subsec:model}. Since $[g_1],\ldots,[g_t]$ are
linearly independent in $N/\n N$, there are $S$-linear maps
$\lambda_i\colon N\to N/\n N\to\kappa$ with
\[
  \lambda_i\sigma(\bar g_j)=\delta_{ij}\qquad(1\le i,j\le t).
\]
Let $r$ be the length of a finite free resolution of $N$ over $S$.
Proposition~\ref{prop:F} gives derivations $D_i=D_{\lambda_i}$ of $\B$ with
$D_i(e_j)=\delta_{ij}$ for $i,j\le t$, whose commutators
$\theta_i=[\partial,D_i]$ satisfy $\theta_i^u(\B_{k+2u})=0$ whenever $u>k\lfloor r/2\rfloor$.

For $0\le j\le t$ put
\[
  Q_j=R/(g_1,\ldots,g_j),\qquad
  \cR^{(j)}=\cR/(g_1,\ldots,g_j,e_1,\ldots,e_j).
\]
We prove by induction on $j$ that $\cR^{(j)}$ is a free DG $Q_j$-algebra on the
variables $X\setminus\{e_1,\ldots,e_j\}$ which resolves $S$, and that
\begin{equation}
  \pd_{Q_j}S\le\pd_RS-j .
  \label{eq:induction}
\end{equation}
For $j=0$ this is the choice of $\cR$. Let $1\le j\le t$ and assume the
statement for $j-1$. The image of $g_j$ in $Q_{j-1}$ is a nonzerodivisor
which maps to zero in $S$, and it is the differential of the variable $e_j$
of $\cR^{(j-1)}$. Lemma~\ref{lem:onestep}\ref{it:os1}, applied to $T=Q_{j-1}$,
$\cT=\cR^{(j-1)}$ and this element, gives the assertion about $\cR^{(j)}$. The
residue algebra of $\cR^{(j-1)}$ is $\B/(e_1,\ldots,e_{j-1})$. The derivation
$D_j$ maps $e_ib$ to $-e_iD_j(b)$ for $i<j$, since $D_j(e_i)=0$; hence it
induces a derivation $\bar D_j$ of $\B/(e_1,\ldots,e_{j-1})$, still with
$\bar D_j(e_j)=1$. Its commutator with the differential is the map induced by
$\theta_j$, so its $u$-th power vanishes in degree $k+2u$ whenever $u>k\lfloor r/2\rfloor$.
Take $k=\pd_{Q_{j-1}}S$, which is finite by the induction hypothesis, and
any $u$ with $u>k\lfloor r/2\rfloor$. Lemma~\ref{lem:onestep}\ref{it:os2} gives
\[
  \pd_{Q_j}S\le\pd_{Q_{j-1}}S-1\le\pd_RS-j .
\]
This completes the induction, and
\eqref{eq:induction} for $j=t$ is the theorem. \qed

\medskip

The module $N$ and its resolution are never replaced by quotients in this
induction; what changes is only the algebra on which the fixed derivations
act. This is essential. An induction on $t$ which replaces $R$, $I$ and $N$
by $R/(g_1)$, $I/(g_1)$ and $N/S\sigma(\bar g_1)$ does not work, because the
last module may have infinite projective dimension. For instance, let
\[
  R=\kappa[x,y,z]_{(x,y,z)},\qquad I=(x^2,y^2),\qquad
  N=S/(z)\oplus S/(z+x),
\]
with $\sigma\colon I/I^2\cong S^2\twoheadrightarrow N$ the coordinatewise
quotient map. Then $\pd_SN=1$, since $z$ and $z+x$ are nonzerodivisors on
$S$, and for $g_1=x^2+y^2$ one finds
$N/S\sigma(\bar g_1)\cong S/(z,x)$. This module has infinite projective
dimension over $S$: because the annihilator of $x$ in $S$ is $xS$, the minimal free resolution of
$S/(x)$ is infinite, and $z$ is a nonzerodivisor on $S/(x)$.

\section{Quotients of finite projective dimension}
\label{sec:quotients}

\subsection{The residual ideal}
Theorem~\ref{thm:prescribed} is used as follows. In the situation of
Theorem~\ref{thm:quotient}, choose a regular sequence $g_1,\ldots,g_\ell$ in
$I$ with independent images in $N/\n N$, as long as possible, and pass to
\[
  Q=R/(g_1,\ldots,g_\ell),\qquad J=I/(g_1,\ldots,g_\ell),\qquad Q/J=S .
\]
Then $\pd_Q(Q/J)<\infty$, and the grade of the
residual ideal $J$ is $\grade I-\ell$. The question what $I$ looks like has
become the question which ideals of small grade in a local ring have a
cyclic quotient of finite projective dimension. In grade zero, that is, for
ideals consisting of zerodivisors, the answer is
that only the zero ideal does: an ideal with a finite free resolution has a
well-defined rank, namely the alternating sum of the ranks of the free
modules, and this rank is seen at every associated prime. In grade one the
answer is that the ideal is principal, provided the ring has depth one at
every associated prime of the quotient; this follows from the
factorization theorem of Buchsbaum and Eisenbud \cite[Cor.~5.2]{BE74}. We state the
grade-zero fact for modules, because the module form is used again in
Section~\ref{sec:differentials}, at the associated primes of a complete
intersection.

\begin{lemma}
\label{lem:fullrank}
Let $T$ be a local ring and $M$ a finitely generated $T$-module with
$\pd_TM<\infty$.
\begin{enumerate}
\item\label{it:fr1} The modules $M_\p$ which are free over $T_\p$, for prime
  ideals $\p$ of $T$, all have the same rank, and $M_\p$ is free for every
  $\p\in\Ass T$.
\item\label{it:fr2} If $M_{\p_0}$ is free of rank $s$ for some prime ideal $\p_0$
  of $T$, then every surjection $\pi\colon T^s\twoheadrightarrow M$ is an
  isomorphism.
\item\label{it:fr3} If $M=T/J$ for an ideal $J\subsetneq T$ which is contained in
  an associated prime of $T$, then $J=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fr1} Let $E$ be the alternating sum of the ranks of the modules in a
finite free resolution of $M$. For a prime $\p$ such that $M_\p$ is free, the
localized resolution is a split exact sequence of free modules, so $M_\p$ has
rank $E$. For $\p\in\Ass T$ the ring $T_\p$ has depth zero, so $M_\p$ is free
by the Auslander--Buchsbaum formula
\cite[\href{https://stacks.math.columbia.edu/tag/090V}{Tag~090V}]{stacks-project}.

\ref{it:fr2} The case $s=0$ is trivial. By~\ref{it:fr1}, $M_\p$ is free of
rank $s$ for every $\p\in\Ass T$, so $\pi_\p$ is a surjection between free
modules of the same finite rank over a local ring, and therefore an
isomorphism. The kernel of $\pi$ is a submodule of $T^s$ which vanishes at
every associated prime of $T^s$. Its associated primes are among those of
$T^s$
\cite[\href{https://stacks.math.columbia.edu/tag/02M3}{Tag~02M3}]{stacks-project},
so it has none, and it is zero
\cite[\href{https://stacks.math.columbia.edu/tag/0587}{Tag~0587}]{stacks-project}.

\ref{it:fr3} If $J\subseteq \p_0\in\Ass T$, then $(T/J)_{\p_0}$ is nonzero and
cyclic, and it is free by~\ref{it:fr1}, hence free of rank one. Part~\ref{it:fr2},
applied to $T\twoheadrightarrow T/J$, gives $J=0$.
\end{proof}

Equivalently, a nonzero proper ideal with a cyclic quotient of finite
projective dimension contains a nonzerodivisor; this ideal form is classical.

\begin{lemma}
\label{lem:heightone}
Let $Q$ be a local ring and $J$ an ideal with
$\pd_Q(Q/J)<\infty$. If $\depth Q_\p=1$ for every associated prime $\p$ of
$Q/J$, then $J=aQ$ for a nonzerodivisor $a$ of $Q$.
\end{lemma}

\begin{proof}
The ideal $J$ is nonzero, since otherwise the associated primes of $Q$, at
which $Q$ has depth zero, would be associated to $Q/J$. It has a finite free
resolution, so by \cite[Cor.~5.2]{BE74} we have $J=aJ'$ for a nonzerodivisor
$a$ and an ideal $J'$ which is either $Q$ or contains a $Q$-regular sequence
of length two. Multiplication
by $a$ is an isomorphism of $Q/J'$ onto $aQ/aJ'=aQ/J\subseteq Q/J$, hence
\[
  \Ass(Q/J')\subseteq\Ass(Q/J).
\]
If $J'\ne Q$, choose
$\p\in\Ass(Q/J')$. Then $\p\supseteq J'$ contains a $Q$-regular sequence of length
two, which is also $Q_\p$-regular, so $\depth Q_\p\ge2$, while $\depth Q_\p=1$
because $\p\in\Ass(Q/J)$. This
contradiction shows $J'=Q$ and $J=aQ$.
\end{proof}

If $Q$ is Cohen--Macaulay, the hypothesis of Lemma~\ref{lem:heightone} says
that every associated prime of $Q/J$ has height one.

\subsection{Proof of Theorem~\ref{thm:quotient}}
Choose an $R$-regular sequence $g_1,\ldots,g_\ell$ in $I$ such that
$[g_1],\ldots,[g_\ell]$ are linearly independent in $N/\n N$ and which is
maximal with these two properties. It exists, since the empty sequence has
them and linear independence bounds the length by $\mu_S(N)$. Let
\[
  Q=R/(g_1,\ldots,g_\ell),\qquad J=I/(g_1,\ldots,g_\ell).
\]
Then $Q/J=S$ is non-trivial, and
Theorem~\ref{thm:prescribed} gives $\pd_QS<\infty$. If $J\ne0$, then $J$ is
contained in no associated prime of $Q$ by
Lemma~\ref{lem:fullrank}\ref{it:fr3}; by prime avoidance
\cite[\href{https://stacks.math.columbia.edu/tag/00DS}{Tag~00DS}]{stacks-project}
it contains a nonzerodivisor of $Q$, whose lift to $I$ prolongs
$g_1,\ldots,g_\ell$ to an $R$-regular sequence in $I$. Hence
\begin{equation}
  \ell<\grade I\qquad\text{if }J\ne0 .
  \label{eq:residual}
\end{equation}

\emph{The images span.} We show that $[g_1],\ldots,[g_\ell]$ span $N/\n N$.
If $J=0$, then $g_1,\ldots,g_\ell$ generate $I$, and their images span
because $\sigma$ is surjective. Let $J\ne0$, and suppose that the span $W$ of
$[g_1],\ldots,[g_\ell]$ is a proper subspace. The set
\[
  I''=\{g\in I:\ [g]\in W\}
\]
is an ideal of $R$, and $I''\ne I$ because $I\to N/\n N$ is surjective. Let
$\p_1,\ldots,\p_s$ be the inverse images in $R$ of the associated primes of
$Q$; none of them contains $I$, since $J$ is contained in no associated prime
of $Q$. By prime avoidance
\cite[\href{https://stacks.math.columbia.edu/tag/00DS}{Tag~00DS}]{stacks-project}
there is $g_{\ell+1}\in I$ outside $I''\cup\p_1\cup\cdots\cup\p_s$. Then
$g_1,\ldots,g_{\ell+1}$ is $R$-regular and $[g_1],\ldots,[g_{\ell+1}]$ are
linearly independent, contradicting maximality. Thus
\[
  \ell=\mu_S(N).
\]

\emph{Parts} \ref{it:q1} \emph{and} \ref{it:q2}. A regular sequence in $I$ has
length at most $\grade I$ \cite[Thm.~16.7]{Mat86}, so
$\mu_S(N)=\ell\le\grade I$, which is~\ref{it:q1}. If $\mu_S(N)\ge\grade I$,
then $\ell=\grade I$, and \eqref{eq:residual} gives $J=0$. Hence
$I=(g_1,\ldots,g_\ell)$, and the $\ell$ independent elements $[g_i]$ form a
basis of $N/\n N$. This proves~\ref{it:q2}.

\emph{Part} \ref{it:q3}. Suppose $\mu_S(N)=\grade I-1$ and $\depth R_\p=\grade I$
for every $\p\in\Ass_RS$. Then $\ell=\mu_S(N)=\grade I-1$. The associated primes of the
$Q$-module $Q/J=S$ are the ideals $\bar\p=\p/(g_1,\ldots,g_\ell)$ with
$\p\in\Ass_RS$. For such $\p$ the sequence $g_1,\ldots,g_\ell$ is
$R_\p$-regular and $Q_{\bar\p}=R_\p/(g_1,\ldots,g_\ell)$, so
\cite[\href{https://stacks.math.columbia.edu/tag/090R}{Tag~090R}]{stacks-project}
\[
  \depth Q_{\bar\p}=\depth R_\p-\ell=1 .
\]
Lemma~\ref{lem:heightone} gives $J=aQ$
with $a$ a nonzerodivisor of $Q$. For a lift $g_{\ell+1}\in I$ of $a$, the sequence
$g_1,\ldots,g_\ell,g_{\ell+1}$ is $R$-regular and generates $I$. \qed

\medskip

Only one regular sequence is chosen in this proof. The three parts
correspond to three possibilities for the residual ideal: its grade cannot
be negative, it vanishes in grade zero, and it is principal in grade one
under the depth condition of part~\ref{it:q3}. When $J$ has grade two or more there is no such conclusion:
in Proposition~\ref{prop:domain} the ring $R$ is regular, the residual ideal has height two and $N=0$.

\section{Differentials}
\label{sec:differentials}

\subsection{The Jacobian image}
\label{subsec:setting}
Let $k$ be a field and $S$ a non-trivial local $k$-algebra essentially of finite
type. Fix a polynomial ring $k[x_1,\ldots,x_v]$, an ideal $\mathfrak a$ of it
contained in a prime ideal $\q$, and put $\Lambda=k[x_1,\ldots,x_v]/\mathfrak a$, such
that $S=\Lambda_{\q/\mathfrak a}$. Let
\[
  R=k[x_1,\ldots,x_v]_\q,\qquad I=\mathfrak aR,\qquad S=R/I .
\]
Then $(R,\n,\kappa)$ is a regular local ring, so that
Theorem~\ref{thm:quotient} applies with $\grade I=\height_RI$, and $\Omg{R/k}$ is free on
$\dif x_1,\ldots,\dif x_v$. The conormal sequence of $k\to R\to S$ reads
\[
  I/I^2\xrightarrow{\ \delta\ }S\otimes_R\Omg{R/k}\cong S^v
  \longrightarrow\Omg{S/k}\longrightarrow0,
  \qquad\delta(\bar f)=\sum_{i=1}^v\frac{\partial f}{\partial x_i}\,\dif x_i .
\]
We call the image $\delta(I/I^2)$ of $\delta$ the \emph{Jacobian image}, and we
write $\sigma$ for $\delta$ regarded as a map onto it; it plays the role of
$N$ in Theorem~\ref{thm:quotient}. Thus
\begin{equation}
  \sigma\colon I/I^2\twoheadrightarrow \delta(I/I^2),\qquad
  0\longrightarrow \delta(I/I^2)\longrightarrow S^v\longrightarrow\Omg{S/k}
  \longrightarrow0 .
  \label{eq:conormal}
\end{equation}
Since $S^v$ is free, $\pd_S\delta(I/I^2)<\infty$ if and only if
$\pd_S\Omg{S/k}<\infty$. In that case $\delta(I/I^2)$ is a quotient of the conormal module
with finite projective dimension, and Theorem~\ref{thm:quotient} applies.
The number $\mu_S(\delta(I/I^2))$ is the minimal number of generators of the module generated
by the rows of the Jacobian matrix of a generating set of $\mathfrak a$; it
is at least the rank of that matrix at the closed point.
Theorem~\ref{thm:quotient}\ref{it:q1} says that
\[
  \mu_S(\delta(I/I^2))\le\height I,
\]
and what has to be shown is that $\mu_S(\delta(I/I^2))$ is not smaller. Since the number of generators of a module
can only drop under localization, it suffices to bound the rank of $\delta(I/I^2)$ from
below at a generic point, where it is computed by the classical Jacobian
criterion.

For a homomorphism of rings $A\to B$ we write $H_1(L_{B/A})$ for the first
homology of the naive cotangent complex of $B$ over $A$
\cite[\href{https://stacks.math.columbia.edu/tag/00S0}{Tag~00S0}]{stacks-project}.
It vanishes when $B$ is a localization of a polynomial ring over $A$
\cite[\href{https://stacks.math.columbia.edu/tag/08Q1}{Tag~08Q1},
\href{https://stacks.math.columbia.edu/tag/00S7}{Tag~00S7}]{stacks-project},
it is $\mathfrak b/\mathfrak b^2$ when $A\to B$ is surjective with kernel
$\mathfrak b$
\cite[\href{https://stacks.math.columbia.edu/tag/07BP}{Tag~07BP}]{stacks-project},
and for a field extension $K/k$ it vanishes if and only if $K$ is separable
over $k$
\cite[\href{https://stacks.math.columbia.edu/tag/0322}{Tag~0322}]{stacks-project}.
For homomorphisms $A\to B\to C$ such that $\Omg{B/A}$ is a free $B$-module
there is the exact \emph{Jacobi--Zariski sequence}
\cite[\href{https://stacks.math.columbia.edu/tag/00S2}{Tag~00S2}]{stacks-project}
\begin{equation}
\begin{split}
  H_1(L_{B/A})\otimes_BC&\longrightarrow H_1(L_{C/A})\longrightarrow
  H_1(L_{C/B})\\
  &\longrightarrow\Omg{B/A}\otimes_BC\longrightarrow\Omg{C/A}
  \longrightarrow\Omg{C/B}\longrightarrow0 .
\end{split}
  \label{eq:JZ}
\end{equation}

\begin{lemma}
\label{lem:rank}
Let $\eta$ be a minimal prime of $S$ such that $K=S_\eta$ is a field, let
$\p\subseteq R$ be its inverse image. Then
\[
  \dim_K\delta(I/I^2)_\eta=\height_R\p-\dim_KH_1(L_{K/k}),
\]
and $H_1(L_{K/k})=0$ if $K$ is separably generated over $k$. Consequently
\[
  \mu_S(\delta(I/I^2))\ \ge\ \height_R\p-\dim_KH_1(L_{K/k})\ \ge\ \height_RI-\dim_KH_1(L_{K/k}) .
\]
\end{lemma}

\begin{proof}
Since $R_\p/IR_\p=S_\eta$ is a field, $IR_\p=\p R_\p$, and the localization of
$\delta$ at $\eta$ is the map
\begin{equation}
  \p R_\p/(\p R_\p)^2\longrightarrow\Omg{R_\p/k}\otimes_{R_\p}K,
  \qquad f\longmapsto\dif f,
  \label{eq:cotangent}
\end{equation}
with image $\delta(I/I^2)_\eta$. In the Jacobi--Zariski sequence \eqref{eq:JZ}
of $k\to R_\p\to K$ the first term vanishes, because $R_\p$ is a localization
of a polynomial ring over $k$, and $H_1(L_{K/R_\p})=\p R_\p/(\p R_\p)^2$ maps
to $\Omg{R_\p/k}\otimes_{R_\p}K$ by \eqref{eq:cotangent}. Hence
$H_1(L_{K/k})$ is the kernel of \eqref{eq:cotangent}. The ring $R_\p$ is a
regular local ring
\cite[\href{https://stacks.math.columbia.edu/tag/0AFS}{Tag~0AFS}]{stacks-project}
of dimension $\height_R\p$, so the source of \eqref{eq:cotangent} has dimension
$\height_R\p$, and $\dim_K\delta(I/I^2)_\eta=\height_R\p-\dim_KH_1(L_{K/k})$. If $K$ is
separably generated over $k$, then it is separable over $k$
\cite[\href{https://stacks.math.columbia.edu/tag/030X}{Tag~030X}]{stacks-project},
so $H_1(L_{K/k})=0$. Finally
$\mu_S(\delta(I/I^2))\ge\dim_K\delta(I/I^2)_\eta$, and $\height_R\p\ge\height_RI$ because $I\subseteq\p$.
\end{proof}

The vector space $H_1(L_{K/k})$ depends only on the field extension $K/k$,
and it vanishes exactly when $K$ is separable over $k$
\cite[\href{https://stacks.math.columbia.edu/tag/0322}{Tag~0322}]{stacks-project}.
Its dimension is what the Jacobian matrix fails to see in positive
characteristic. Localizing \eqref{eq:conormal} at $\eta$ gives the first
of the equalities
\[
  \dim_K\delta(I/I^2)_\eta=v-\dim_K\Omg{K/k},\qquad
  \height_R\p=v-\trdeg_kK,
\]
and the second is the dimension formula for $k\to k[x_1,\ldots,x_v]$, which
is an equality because a field is universally catenary
\cite[\href{https://stacks.math.columbia.edu/tag/02IJ}{Tag~02IJ}]{stacks-project}.
Comparing with Lemma~\ref{lem:rank},
\[
  \dim_KH_1(L_{K/k})=\dim_K\Omg{K/k}-\trdeg_kK ,
\]
which is Cartier's equality \cite[Thm.~26.10]{Mat86}; there it is stated over a
perfect base field, here the prime field $k_0$ of $k$, with the kernel of
$K\otimes_k\Omg{k/k_0}\to\Omg{K/k_0}$ in place of $H_1(L_{K/k})$; the two agree by the
Jacobi--Zariski sequence of $k_0\to k\to K$, since $H_1(L_{K/k_0})=0$. It is not used in this
paper.

\subsection{Proof of Theorem~\ref{thm:B}}
\label{subsec:proofB}
Theorem~\ref{thm:quotient} needs no injectivity of the conormal map, so it is
applied first. Everything else then follows from one computation at the
associated primes of $S$. Let $\eta$ be the minimal prime of the theorem, let
$K=S_\eta$ and $\p$ be as in Lemma~\ref{lem:rank}.

\medskip
\emph{Complete intersection.} By Lemma~\ref{lem:rank}, where $H_1(L_{K/k})=0$ because $K$
is separably generated,
\[
  \mu_S(\delta(I/I^2))\ge \height_R\p\ge\height_RI .
\]
Theorem~\ref{thm:quotient}\ref{it:q2} gives $\mu_S(\delta(I/I^2))=\height_RI$ and shows
that $I$ is generated by an $R$-regular sequence of length $\height_RI$; then
$\height_R\p=\height_RI$. Thus $S$ is a complete intersection over $k$. Clearing
denominators, which are units of $R$, we may take the generators
$f_1,\ldots,f_{\height_RI}$ in $\mathfrak a$. Let
\[
  \Phi\colon S^{\height_RI}\longrightarrow S^v
\]
be the $S$-linear map sending the $i$-th basis vector to $\delta(\bar f_i)$.
It is the composite of the surjection $S^{\height_RI}\twoheadrightarrow I/I^2$ given by
the $\bar f_i$ with $\delta$, so its image is $\delta(I/I^2)$ and its cokernel
is $\Omg{S/k}$ by \eqref{eq:conormal}.

\medskip
\emph{At the associated primes.} By Lemma~\ref{lem:rank},
$\dim_K\delta(I/I^2)_\eta=\height_R\p=\height_RI$, so $(\Omg{S/k})_\eta$ is free of
rank $v-\height_RI$ over $K$. Let $\rr\in\Ass S$. By
Lemma~\ref{lem:fullrank}\ref{it:fr1}, $(\Omg{S/k})_\rr$ is free of rank $v-\height_RI$.
Hence the projection $S_\rr^v\to(\Omg{S/k})_\rr$ splits, and its kernel
$\delta(I/I^2)_\rr$ is free of rank $\height_RI$. The map $\Phi_\rr$ maps $S_\rr^{\height_RI}$ onto
this kernel, so it is an isomorphism onto it, and $\Phi_\rr$ is a split
injection. Its reduction modulo $\rr S_\rr$ is therefore injective, so some maximal minor $\Delta$ of the Jacobian matrix
$(\partial f_i/\partial x_j)$ is a unit in $S_\rr$ (take $\Delta=1$ if
$I=0$). Let $\tilde\rr\subseteq\q$ be the inverse image of $\rr$ in
$k[x_1,\ldots,x_v]$. After renumbering the variables, the $k$-algebra
$k[x_1,\ldots,x_v]_\Delta/(f_1,\ldots,f_{\height_RI})$ is standard smooth
\cite[\href{https://stacks.math.columbia.edu/tag/00T8}{Tag~00T8}]{stacks-project},
hence smooth
\cite[\href{https://stacks.math.columbia.edu/tag/00T7}{Tag~00T7}]{stacks-project},
and its local ring at $\tilde\rr$ is regular
\cite[\href{https://stacks.math.columbia.edu/tag/00TT}{Tag~00TT}]{stacks-project}.
This local ring is $S_\rr$, because $f_1,\ldots,f_{\height_RI}$ generate $\mathfrak a$
after localization at $\q$, hence also after localization at $\tilde\rr$. A
regular local ring is a domain
\cite[\href{https://stacks.math.columbia.edu/tag/00NP}{Tag~00NP}]{stacks-project},
and $S_\rr$ has depth zero, so $S_\rr$ is a field which is essentially smooth
over $k$.

\medskip
\emph{Conclusion.} The kernel of $\Phi$ is a submodule of $S^{\height_RI}$, and the
nilradical of $S$ is an ideal of $S$. Both vanish at every associated prime
of $S$, the first because $\Phi_\rr$ is injective and the second because
$S_\rr$ is a field. As in the proof of Lemma~\ref{lem:fullrank}\ref{it:fr2},
both are zero
\cite[\href{https://stacks.math.columbia.edu/tag/02M3}{Tag~02M3},
\href{https://stacks.math.columbia.edu/tag/0587}{Tag~0587}]{stacks-project}.
Thus $S$ is reduced, every associated prime of $S$ is minimal, which gives the
assertion on the minimal primes, and $\Phi$ is injective. Since $\Phi$ factors
through the surjection $S^{\height_RI}\twoheadrightarrow I/I^2$, both maps are
isomorphisms, and \eqref{eq:conormal} becomes the exact sequence
\begin{equation}
  0\longrightarrow I/I^2\cong S^{\height_RI}\xrightarrow{\ \delta\ }S^v
  \longrightarrow\Omg{S/k}\longrightarrow0 .
  \label{eq:exact}
\end{equation}
Hence $\pd_S\Omg{S/k}\le1$. No separability is used after the first step. \qed

\subsection{Characteristic zero and perfect fields}
In characteristic zero there is no hypothesis on generic points in
Theorem~\ref{thm:A}, so one must show that the local rings of $S$ at its
generic points are fields. They have depth zero, so their modules of
differentials are free, and in characteristic zero freeness of the module of
differentials characterizes regularity.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $\eta$ be a minimal prime of $S$ and $\tilde\eta$ its inverse image in
$\Lambda$, so that $S_\eta=\Lambda_{\tilde\eta}$. The ring $S_\eta$ has depth
zero, so $(\Omg{\Lambda/k})_{\tilde\eta}=(\Omg{S/k})_\eta$ is free by the
Auslander--Buchsbaum formula. Since $\operatorname{char}k=0$, the local ring
$\Lambda_{\tilde\eta}$ is therefore regular
\cite[\href{https://stacks.math.columbia.edu/tag/00TX}{Tag~00TX}]{stacks-project},
hence a domain
\cite[\href{https://stacks.math.columbia.edu/tag/00NP}{Tag~00NP}]{stacks-project}.
Being of dimension zero, it is a field. This field is finitely generated over
$k$, hence separably generated since $\operatorname{char}k=0$
\cite[\href{https://stacks.math.columbia.edu/tag/0322}{Tag~0322},
\href{https://stacks.math.columbia.edu/tag/030O}{Tag~030O}]{stacks-project}.
Apply Theorem~\ref{thm:B}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:perfect}]
Let $\eta$ be a minimal prime with $S_\eta$ reduced. A reduced local ring
of dimension zero is a field, and $S_\eta$ is finitely generated over $k$ as
a field. Every extension of a perfect field is separable
\cite[\href{https://stacks.math.columbia.edu/tag/030Y}{Tag~030Y},
\href{https://stacks.math.columbia.edu/tag/030Z}{Tag~030Z}]{stacks-project},
and a finitely generated separable extension is separably generated
\cite[\href{https://stacks.math.columbia.edu/tag/030O}{Tag~030O}]{stacks-project}.
Apply Theorem~\ref{thm:B}.
\end{proof}

\begin{remark}
\label{rem:nonreduced}
The hypotheses of Theorem~\ref{thm:B} and Corollary~\ref{cor:perfect} cannot be
dropped. For every field $k$ of positive
characteristic $p$ the ring
\[
  S=\bigl(k[x,y]/(x^{2p},x^py^p,y^{2p})\bigr)_{(x,y)}
\]
has $\Omg{S/k}\cong S^2$, because the differentials of the three equations
vanish, and it is not a complete intersection, because its defining ideal has
height two and three minimal generators. For $k=\F_p$ the residue field of
its unique minimal prime $\eta$ is separable over $k$; so the hypothesis of
Theorem~\ref{thm:B} concerns the local ring $S_\eta$ and not only its residue
field, and reducedness cannot be dropped in Corollary~\ref{cor:perfect}.
\end{remark}

\section{The imperfection-degree threshold}
\label{sec:threshold}

Theorems~\ref{thm:A} and~\ref{thm:B} settle the conjecture when some generic
point is separably generated. It remains to determine what happens for
reduced algebras over an imperfect field, where the Jacobian image can be too
small.

\subsection{One element short}
When no generic point is separably generated, Lemma~\ref{lem:rank} still
bounds $\mu_S(\delta(I/I^2))$ from below by $\height_RI-\dim_KH_1(L_{K/k})$. If this dimension is
at most one, the regular sequence of Theorem~\ref{thm:quotient} is at most
one element short, and Theorem~\ref{thm:quotient}\ref{it:q3} applies.

\begin{corollary}
\label{cor:defect}
Let $k$ be a field and let $S$ be a non-trivial reduced local $k$-algebra essentially
of finite type with $\pd_S\Omg{S/k}<\infty$. If
$\dim_{S_\eta}H_1(L_{S_\eta/k})\le1$ for every
minimal prime $\eta$ of $S$, then $S$ is a complete intersection over $k$.
\end{corollary}

\begin{proof}
Use the notation of \S\ref{subsec:setting}. Since $S$ is reduced, every
$S_\eta$ is a field and $\Ass_RS$ consists of the inverse images $\p_\eta$
of the minimal primes $\eta$ of $S$. Then $\height_R\p_\eta\ge\height_RI$.
Lemma~\ref{lem:rank} gives
\[
  \mu_S(\delta(I/I^2))\ \ge\ \height_R\p_\eta-\dim_{S_\eta}H_1(L_{S_\eta/k})\ \ge\ \height_RI-1\qquad\text{for every }\eta .
\]
If $\mu_S(\delta(I/I^2))\ge\height_RI$, Theorem~\ref{thm:quotient}\ref{it:q2} shows that $S$ is a complete
intersection. Otherwise $\mu_S(\delta(I/I^2))=\height_RI-1$ and
\[
  \height_R\p_\eta\le \mu_S(\delta(I/I^2))+1\le\height_RI,
\]
so $\height_R\p_\eta=\height_RI$ for every $\eta$. As $R$ is regular, this says that
$\depth R_\p=\grade I$ for every associated prime $\p$ of the $R$-module $S$,
and Theorem~\ref{thm:quotient}\ref{it:q3} applies.
\end{proof}

In positive characteristic $p$ the dimension of $H_1(L_{K/k})$ is bounded by the size
of a $p$-basis of $k$: the Jacobi--Zariski sequence of $\F_p\to k\to K$ embeds
$H_1(L_{K/k})$ into $K\otimes_k\Omg{k/\F_p}$, and $\Omg{k/\F_p}$ has a basis
indexed by a $p$-basis of $k$. This explains the form of
Theorem~\ref{thm:C}: $H_1(L_{K/k})$ has dimension at most one for all extensions $K/k$ exactly
when $[k:k^p]\le p$.

\begin{proof}[Proof of Theorem~\ref{thm:C}, \ref{it:C1}$\Rightarrow$\ref{it:C2}]
Write $[k:k^p]=p^j$ with $j\le1$, so that $\dim_k\Omg{k/\F_p}=j$ by the
description of differentials through $p$-bases
\cite[\href{https://stacks.math.columbia.edu/tag/07P2}{Tag~07P2}]{stacks-project}.
Let $K/k$ be a field extension. Every extension of the perfect field $\F_p$ is
separable
\cite[\href{https://stacks.math.columbia.edu/tag/030Y}{Tag~030Y},
\href{https://stacks.math.columbia.edu/tag/030Z}{Tag~030Z}]{stacks-project},
so $H_1(L_{K/\F_p})=0$, and the Jacobi--Zariski sequence
\eqref{eq:JZ} of $\F_p\to k\to K$ gives an injection
\[
  H_1(L_{K/k})\ \hookrightarrow\ K\otimes_k\Omg{k/\F_p} .
\]
Hence
\[
  \dim_KH_1(L_{K/k})\le j\le1 .
\]
Thus every reduced $S$ as
in~\ref{it:C2} satisfies the hypothesis of Corollary~\ref{cor:defect}, which
proves~\ref{it:C2}.
\end{proof}

\subsection{A domain with free differentials}
For the converse we need, over every field with $[k:k^p]>p$, a reduced
algebra with differentials of finite projective dimension which is not a
complete intersection. The construction rests on one observation: in
positive characteristic $p$ a polynomial in $p$-th powers has zero differential, so
equations in $p$-th powers do not affect the module of differentials. Over a
perfect field such equations produce nilpotents, as in
Remark~\ref{rem:nonreduced}. Over an imperfect field one can shift $p$-th powers by
constants which are not $p$-th powers and obtain domains. Two $p$-independent
constants suffice to transport the monomial curve $(t^3,t^4,t^5)$, which
is not a complete intersection; with only one, $H_1(L_{K/k})$ has dimension at most one and
Corollary~\ref{cor:defect} applies.

\begin{proposition}
\label{prop:domain}
Let $k$ be a field of positive characteristic $p$ containing two $p$-independent
elements $a,b$, for instance $k=\F_p(a,b)$. In the polynomial ring $k[x,y,z]$
put
\begin{equation}
\begin{split}
  &U=x^p-a,\qquad V=y^p-b,\qquad W=z^p-a,\\
  &I=(V^2-UW,\ VW-U^3,\ W^2-U^2V),
\end{split}
  \label{eq:UVW}
\end{equation}
let $\m=(U,V,z-x)$ and $R=k[x,y,z]_\m$, $S=R/IR$. Then $S$ is a
one-dimensional local domain over $k$, it is not a complete intersection, and
\begin{equation}
  \Omg{S/k}\cong S^3,\qquad\pd_S\Omg{S/k}=0 .
  \label{eq:free}
\end{equation}
\end{proposition}

\begin{proof}
\medskip
\emph{The monomial curve.} For independent variables $U,V,W$ the homomorphism
\begin{equation}
\begin{split}
  k[U,V,W]/(V^2-UW,\ VW-U^3,\ W^2-U^2V)&\longrightarrow k[t],\\
  (U,V,W)&\longmapsto(t^3,t^4,t^5),
\end{split}
  \label{eq:semigroup}
\end{equation}
is an isomorphism onto $\Gamma:=k[t^3,t^4,t^5]$: the three relations reduce
every monomial to a $k[U]$-linear combination of $1,V,W$, and the images of
these normal forms have exponents in distinct residue classes modulo three,
so they are linearly independent. This holds for every $p$, including
$p=2,3$.

\medskip
\emph{Primality and dimension.} Since $k[U,V,W]=k[x^p,y^p,z^p]$, the ring
$k[x,y,z]$ is free of rank $p^3$ over $k[U,V,W]$, and by
\eqref{eq:semigroup}
\[
  k[x,y,z]/I\ \cong\ \Gamma[x,y,z]/(x^p-a-t^3,\ y^p-b-t^4,\ z^p-a-t^5),
\]
which is free of rank $p^3$ over $\Gamma$ because the three equations are monic
in separate variables. In particular $\dim k[x,y,z]/I=1$. Let
$F=k(t)=\Frac \Gamma$. The generic fibre
$F[x,y,z]/(x^p-(a+t^3),\,y^p-(b+t^4),\,z^p-(a+t^5))$ is a field if and only
if $a+t^3,\,b+t^4,\,a+t^5$ are $p$-independent over $F^p$, that is, if and
only if their differentials are linearly independent in $\Omg{F/\F_p}$
\cite[\href{https://stacks.math.columbia.edu/tag/07P2}{Tag~07P2}]{stacks-project}.
Since $k\to F$ is a purely transcendental, hence separable, extension, the
map $F\otimes_k\Omg{k/\F_p}\to\Omg{F/\F_p}$ is injective and
$\Omg{F/\F_p}=(F\otimes_k\Omg{k/\F_p})\oplus F\,\dif t$, so $\dif a,\dif b,\dif t$ are
linearly independent. With respect to these three elements the differentials
of $a+t^3,\,b+t^4,\,a+t^5$ have coefficient matrix
\[
  \begin{pmatrix}1&0&3t^2\\0&1&4t^3\\1&0&5t^4\end{pmatrix}.
\]
Its determinant $5t^4-3t^2=t^2(5t^2-3)$ is a nonzero polynomial in the transcendental element $t$ in every
characteristic ($t^4+t^2$ for $p=2$, $2t^4$ for $p=3$). Hence the generic
fibre is a field of degree $p^3$ over $F$, and the free $\Gamma$-algebra
$k[x,y,z]/I$ embeds into it, so $I$ is a prime ideal of height two.

\medskip
\emph{The maximal ideal.} The residue ring $k[x,y,z]/(U,V,z-x)$ is the field
$k(a^{1/p},b^{1/p})$, so $\m$ is maximal with $\height\m=3$, and
$U,V,\tau:=z-x$ is a regular system of parameters of the regular local ring
$R$. One has $W=(x+\tau)^p-a=U+\tau^p$, so $I\subseteq\m^2$ and $S=R/IR$ is a
one-dimensional local domain with $\height_RIR=2$.

\medskip
\emph{Not a complete intersection.} Let $\kappa=R/\m R$ and write $u^*$ for the
initial form of $u\in R$ in the associated graded ring
$\gr_\m R=\kappa[U^*,V^*,\tau^*]$. The
initial forms of the three generators are $V^{*2}-U^{*2}$, $U^*V^*$ and
$U^{*2}$ (note $W^*=U^*$ since $\tau^p\in\m^2$), which are linearly independent
in $\m^2/\m^3$. Since $\m IR\subseteq\m^3$, the three generators are linearly
independent modulo $\m IR$, so $\mu_R(IR)=3>2=\height_RIR$. An ideal of $R$ generated
by a regular sequence of length $c$ has height $c$ and is minimally generated by
$c$ elements, so $IR$ is not generated by an $R$-regular sequence, and $S$ is
not a complete intersection \cite[Thm.~21.2(ii)]{Mat86}.

\medskip
\emph{Free differentials.} Each generator of $I$ is a polynomial in $U,V,W$,
and $\dif U=\dif V=\dif W=0$ in $\Omg{k[x,y,z]/k}$. Hence the conormal map
$I/I^2\to S\otimes_R\Omg{R/k}=S^3$ is zero and $\Omg{S/k}\cong S^3$, proving
\eqref{eq:free}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}, \ref{it:C2}$\Rightarrow$\ref{it:C1}]
If $[k:k^p]>p$, then $k$ contains two $p$-independent elements $a,b$, and the
ring $S$ of Proposition~\ref{prop:domain} is a reduced local $k$-algebra
essentially of finite type with free module of differentials which is not a
complete intersection. Hence \ref{it:C2} fails. This includes fields of infinite
imperfection degree.
\end{proof}


\begin{thebibliography}{Stacks}
\raggedright

\bibitem[AH94]{AH94}
L.~L.~Avramov and J.~Herzog,
\emph{Jacobian criteria for complete intersections. The graded case},
Invent. Math. \textbf{117} (1994), no.~1, 75--88.
\href{https://doi.org/10.1007/BF01232235}{doi:10.1007/BF01232235}.

\bibitem[BE74]{BE74}
D.~A.~Buchsbaum and D.~Eisenbud,
\emph{Some structure theorems for finite free resolutions},
Adv. Math. \textbf{12} (1974), 84--139.
\href{https://doi.org/10.1016/S0001-8708(74)80019-8}{doi:10.1016/S0001-8708(74)80019-8}.

\bibitem[BGP24]{BGP24}
B.~Briggs, E.~Grifo and J.~Pollitz,
\emph{Bounds on cohomological support varieties},
Trans. Amer. Math. Soc. Ser. B \textbf{11} (2024), 703--726.
\href{https://doi.org/10.1090/btran/182}{doi:10.1090/btran/182}.

\bibitem[Bri22]{Bri22}
B.~Briggs,
\emph{Vasconcelos' conjecture on the conormal module},
Invent. Math. \textbf{227} (2022), no.~1, 415--428.
\href{https://doi.org/10.1007/s00222-021-01070-0}{doi:10.1007/s00222-021-01070-0}.

\bibitem[Eis80]{Eis80}
D.~Eisenbud,
\emph{Homological algebra on a complete intersection, with an application to
group representations},
Trans. Amer. Math. Soc. \textbf{260} (1980), no.~1, 35--64.
\href{https://doi.org/10.1090/S0002-9947-1980-0570778-7}{doi:10.1090/S0002-9947-1980-0570778-7}.

\bibitem[Gul74]{Gul74}
T.~H.~Gulliksen,
\emph{A change of ring theorem with applications to Poincar\'e series and
intersection multiplicity},
Math. Scand. \textbf{34} (1974), no.~2, 167--183.
\href{https://doi.org/10.7146/math.scand.a-11518}{doi:10.7146/math.scand.a-11518}.

\bibitem[Her81]{Her81}
J.~Herzog,
\emph{Homological properties of the module of differentials},
in: Atas da 6\textsuperscript{a} Escola de \'Algebra (Recife, 1980),
Cole\c{c}\~ao Atas, Sociedade Brasileira de Matem\'atica, 1981.
Reprinted with an appendix by B.~Briggs and S.~B.~Iyengar as
\href{https://arxiv.org/abs/2502.14159}{arXiv:2502.14159}.

\bibitem[Mat86]{Mat86}
H.~Matsumura,
\emph{Commutative ring theory},
Cambridge Studies in Advanced Mathematics \textbf{8},
Cambridge University Press, Cambridge, 1986.

\bibitem[MX26]{MX26}
C.~P.~Mok and Y.~Xu,
\emph{A counterexample to the Eisenbud--Mazur conjecture},
preprint, \href{https://hexagonmath.org/2610.00384v1}{Hexagon 2610.00384v1}, 2026.

\bibitem[Stacks]{stacks-project}
The {Stacks Project Authors},
\textit{Stacks Project},
\url{https://stacks.math.columbia.edu}, 2018.

\bibitem[Tat57]{Tat57}
J.~Tate,
\emph{Homology of Noetherian rings and local rings},
Illinois J. Math. \textbf{1} (1957), no.~1, 14--27.
\href{https://doi.org/10.1215/ijm/1255378502}{doi:10.1215/ijm/1255378502}.

\bibitem[Vas78]{Vas78}
W.~V.~Vasconcelos,
\emph{On the homology of $I/I^2$},
Comm. Algebra \textbf{6} (1978), no.~17, 1801--1809.
\href{https://doi.org/10.1080/00927877808822322}{doi:10.1080/00927877808822322}.

\bibitem[Vas68]{Vas68}
W.~V.~Vasconcelos,
\emph{A note on normality and the module of differentials},
Math. Z. \textbf{105} (1968), 291--293.
\href{https://doi.org/10.1007/BF01125970}{doi:10.1007/BF01125970}.

\end{thebibliography}
\end{document}